\documentclass[11pt]{article}
\usepackage[a4paper,left=26mm,right=26mm,top=23mm,bottom=24mm]{geometry}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{txfonts}
\usepackage{booktabs,microtype,needspace}
\usepackage{fancyhdr}
\newcommand{\runningtitle}{Decomposition and the cost of Horn proofs}
\usepackage[numbers,sort&compress]{natbib}
\usepackage{url}
\usepackage[hidelinks,hypertexnames=false]{hyperref}
\hypersetup{bookmarksnumbered=true,
  pdfauthor={Yangcheng Li},
  pdftitle={Decomposition and the Cost of Bounded-Width Horn Proofs},
  pdfkeywords={Closure operators, definite Horn clauses, auxiliary variables, matroids, parallel connection}}
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{remark}
\newtheorem{example}[theorem]{Example}
\newcommand{\F}{\mathbb F}
\newcommand{\Reg}{\mathcal R}
\newcommand{\N}{\mathbb N_0}
\newcommand{\Sat}{\operatorname{sat}}
\newcommand{\spn}{\operatorname{span}}
\newcommand{\wt}{\operatorname{cost}}
\newcommand{\up}{\mathord{\uparrow}}
\newcommand{\Lang}{\mathcal L}
\allowdisplaybreaks[2]
\begin{document}
\title{Decomposition and the Cost of\\[2pt] Bounded-Width Horn Proofs}
\author{Yangcheng Li\thanks{Email: \texttt{liyc@m.scnu.edu.cn}.}\\[3pt]
\small School of Mathematical Sciences, South China Normal University\\
\small Guangzhou 510631, Guangdong, China}
\date{}
\maketitle
\begin{abstract}
A definite Horn presentation must recover all visible consequences
on every visible input. At fixed premise width we measure its cost
in auxiliary labels, distinct premise sets and single-head rules.
Along a chain of closed sets, a single presentation supplies
presentations of all successive minors with disjoint charges to
these three resources. This gives an exact budget formula for
independent factors, even with polynomial auxiliaries mixing their
coordinates. For linear zero tests on spaces joined along a common
subspace, suppose every shared direction is visible and auxiliaries
are systems of affine linear equations. With no bound on the number
of rules per head, the minimum auxiliary counts add. The entire
budget region adds after deducting one body and one rule for each
repeated pair of shared directions. We also give examples in which
conjunctions attain the full possible saving in auxiliary labels.
For triangles sharing a point we determine the simultaneous minima
when the number of rules per head is bounded.
\end{abstract}

\noindent\textbf{Keywords:} Definite Horn rules, closure operators, auxiliary variables, direct sums, parallel connections.

\noindent\textbf{2020 Mathematics Subject Classification:} 06A15, 03B05, 05B35, 68Q17.

\section{When does sharing shorten a proof?}\label{sec:intro}

Consider the closure generated by two implications
\[
             a,b,p_1\longrightarrow d_1,\qquad
             a,b,p_2\longrightarrow d_2.
\]
Suppose every rule may use at most two premises. Each implication
in isolation needs an intermediate label. Together they need only
one. Derive $h$ from $a,b$ and then $d_i$ from $h,p_i$. Here the
common tests make a proof shorter.

Now take the zero tests of the linear forms
\[
              z,\qquad x_i,\qquad z+x_i\qquad(1\le i\le m)
\]
on independent coordinates $z,x_1,\ldots,x_m$. Any two zeros in
a triple force the third. All the triples can share the test of $z$
without any auxiliary label. If each label can be the head of at
most two rules, the shared test becomes expensive. For $m\ge2$,
exactly $m-2$ auxiliary labels are needed, even with feedback and
arbitrary reuse. Theorem~\ref{thm:fan} also gives the exact costs
in bodies and rules.

These examples distinguish two kinds of sharing. A common
intermediate step can replace several separate computations.
A common conclusion can also collect too many rules. We count
the size of one rule system that works on \emph{every} visible
input, regardless of the number of steps taken on any one input.

\subsection{Presentations and their costs}

A closure $c$ on a finite set $E$ is an extensive, monotone,
idempotent map on $2^E$. A set $F$ is closed if $c(F)=F$. In a predicate system $P$ on a set $X$,
each visible label $e\in E$ denotes a truth set $X_e\subseteq X$.
Write
\[
 X(S)=\bigcap_{e\in S}X_e,\qquad X(\varnothing)=X,\qquad
 c(S)=\{e\in E:X(S)\subseteq X_e\}.
\]
For zero tests of linear forms, $y\in c(S)$ exactly when $y$
belongs to the linear span of $S$. This follows by extending a
basis to separate a form outside that span.

A presentation $\Pi$ has a finite set $H$ of auxiliary labels
disjoint from $E$, and rules $B\to y$ with $B\subseteq E\cup H$ and
$y\in E\cup H$. The set $B$ is a \emph{body}. Starting from
$S\subseteq E$, repeatedly add a head whose body is present until
no new head is available. The resulting set $\Sat_\Pi(S)$ is
the least rule-closed superset of $S$. Cyclic rules are allowed.
A presentation is \emph{conservative} for $c$ if
\begin{equation}\label{eq:complete}
                   \Sat_\Pi(S)\cap E=c(S)\qquad(S\subseteq E).
\end{equation}
Auxiliaries are never supplied as inputs. In the \emph{semantic}
model, we also require~\eqref{eq:complete}. Each auxiliary denotes
an admissible truth set in a specified language $\Lang$. Each rule must be sound
on $X$, meaning that the intersection of the truth sets in the body
is contained in the truth set of the head. Thus every label in $\Sat_\Pi(S)$ holds on $X(S)$.
Different names may denote the same truth set.

Fix an integer width bound $k\ge2$ on $|B|$, and allow at most
$R\in\{2,3,\ldots\}\cup\{\infty\}$ rules with any one head,
visible or auxiliary. Rules form a set. A system of equations, when admissible,
costs one auxiliary label regardless of its length. Put
\[
 \wt(\Pi)=(|H|,\ |\{B:(B\to y)\in\Pi\text{ for some }y\}|,\ |\Pi|).
\]
A body used for several heads is counted once, including the empty
body. For example, $a,b\to c$ and $a,b\to d$ cost one body and
two rules. Write
\[
 \Reg_{k,R}(P)=\{v\in\N^3:\wt(\Pi)\le v
      \text{ componentwise for some admissible presentation of }P\}.
\]
In the conservative model write $c$ in place of $P$. We suppress
fixed parameters, taking $R=\infty$ unless specified. Write $A(P)$
for the least auxiliary count, with $+\infty$ for infeasibility.
The same convention applies to any objective over an empty region.
A region records joint feasibility even if separate minima require
different presentations. We use Minkowski addition of regions,
taking one vector from each summand, and write $\up v=\{w\in\N^3:w\ge v\}$.

\subsection{Connections with earlier work}

\paragraph{Visible equivalence and costs.}
Forward chaining for implicational bases is standard~\cite{ANR}.
Condition~\eqref{eq:complete} is restricted equivalence on the
visible variables~\cite{FKL,BDMT,Lib}. Indeed, the visible parts
of the rule-closed sets are exactly the fixed points of
$S\mapsto\Sat_\Pi(S)\cap E$. One inclusion follows by monotonicity.
For the reverse, a fixed point has its saturation as an extension.
Thus equality of the projected model families is equivalent to
equality of the visible closures. The Steiner extensions in
\cite[Section~5]{BDMT} require that an auxiliary used in a body
be its sole member, with a visible head. We allow several auxiliary
premises and feedback.

Body and clause counts are distinct objectives in Horn minimization
\cite{Key}. Our counting also has a circuit interpretation. In
a monotone circuit with feedback, evaluated at the least fixed
point as in~\cite{Cycl}, assign one AND gate to each distinct body
and one OR gate to each label. An empty AND is true, and an empty OR is false.
Each visible OR gate has an extra
input for its initial value. The three counts are the hidden OR
gates, the AND gates and the wires from AND gates to OR gates.
For acyclic monotone networks, Galbiati and Fischer~\cite{GF}
prove additivity for two outputs with at most one common input.
Here a shared label can itself be derived.

\paragraph{Splitting and recombining.}
Restriction and contraction of closures appear
in~\cite[Section~13.8]{AM}. Decomposition methods for CNF
minimization isolate internal clauses~\cite{BCK,BG}. A related
lower bound charges disjoint classes of bodies
\cite[Lemma~3.6]{Key}. Theorem~\ref{thm:flag} constructs
complete presentations on both sides of a closed cut and tracks
all three costs at once. Theorem~\ref{thm:product} applies the cut
repeatedly to independent factors.

On a common interface Theorem~\ref{thm:normal} describes which
local presentations can be combined by identifying auxiliary
names. Theorem~\ref{thm:conjunction} attains the sharing bound
for conjunctions. For linear tests, Theorem~\ref{thm:linear}
computes the exact correction to the sum of budget regions.
Theorem~\ref{thm:fan} shows why a finite cap on rules per head
changes the answer.

\section{Allocating a presentation along a closed flag}\label{sec:flag}

For $F\subseteq E$, the restriction $P|F$ keeps only the labels
in $F$ on the original objects. The contraction $P/F$ keeps
$E\setminus F$ on $X(F)$. Their closures are
\[
 (c|F)(S)=c(S)\cap F,\qquad
 (c/F)(S)=c(S\cup F)\setminus F,
\]
on their respective ground sets. In the semantic model we require
that dropping visible labels leaves previously admissible predicates
available, and that restricting an admissible predicate to the new
object set is allowed. For instance, on a vector space one can
restrict polynomial equations to a linear subspace by substitution.

\begin{theorem}[Allocation along a flag]\label{thm:flag}
Let $s\ge1$ and $\varnothing=F_0\subsetneq F_1\subsetneq\cdots\subsetneq F_s=E$,
where $F_i$ is closed for every $i\ge1$. In either model, for the
same $k$ and $R$ on all parts,
\begin{equation}\label{eq:flag}
 \boxed{\displaystyle
 \Reg(P)\ \subseteq\
       \sum_{i=1}^s\Reg\bigl((P|F_i)/F_{i-1}\bigr).}
\end{equation}
Here $F_0$ need not be closed. Consequently the minimum of any nonnegative linear combination of
the costs is at least the sum of its minima on these layers.
\end{theorem}
\begin{proof}
First cut at a single closed set $F$. Take a presentation $\Pi$
and put $T=\Sat_\Pi(F)$. By~\eqref{eq:complete}, $T\cap E=F$.
For the restriction keep the auxiliaries in $T$ and all rules
with body contained in $T$. Their heads belong to $T$. Starting
from any $S\subseteq F$, monotonicity ensures that the entire
computation stays in $T$. Thus this presentation computes $c|F$.

For the contraction keep auxiliary labels outside $T$. For every
original rule with head $y\notin T$ include the rule
\[
                          B\setminus T\longrightarrow y .
\]
Its body is nonempty, since $T$ is rule-closed. For every
$S\subseteq E\setminus F$, the outside saturation is exactly
$\Sat_\Pi(S\cup F)\setminus T$. Indeed, all of $T$ follows from $F$,
so one can replay the shorter rules in the original computation.
Conversely, deleting the steps with heads in $T$ from a derivation
leaves a valid sequence of outside steps. In the semantic case
every deleted premise holds throughout $X(F)$, preserving soundness.

The two auxiliary sets are disjoint. No original rule goes to
both parts. More strongly, an original body $B\subseteq T$ can
contribute only to the restriction, and any other body only to
the contraction. Several outside bodies may merge after deletion.
Neither width nor the number of rules with any fixed head increases.
This proves the two-part inclusion. Cut next inside the restriction
at the preceding closed set and continue. Upward closure of the
regions absorbs any unused budget.
\end{proof}

For comparison, in a simple matroid without a head cap, zero
auxiliary cost at width $k$ means that every set containing the
closure of each of its subsets of size at most $k$ is a flat.
Indeed one can use all valid rules of width at most $k$.
This is $k$-closedness, called line-closedness at width two
\cite[Definitions~1.1 and 2.21 in the preprint]{Falk}.
Halsey~\cite{Halsey} proves that intervals of a line-closed
geometry are line-closed. After simplifying the layers, this
recovers the zero-auxiliary conclusion of Theorem~\ref{thm:flag}
in that special case.

\begin{proposition}[Unconditional conclusions]\label{prop:constants}
Put $L=c(\varnothing)$ and
$\tau(L)=(0,\mathbf 1_{L\ne\varnothing},|L|)$. With the same
language on the unchanged object space,
\begin{equation}\label{eq:constants}
                    \Reg(P)=\tau(L)+\Reg(P/L).
\end{equation}
\end{proposition}
\begin{proof}
If $L$ is empty this is immediate. Otherwise cut at $L$. From the
empty input the restriction needs at least one empty body and at
least one rule for each visible label in $L$. Conversely, add
$\varnothing\to x$ for every $x\in L$ to a proof of $P/L$.
This works since $c(S)=c(S\cup L)$ and $X(L)=X$.
\end{proof}

\begin{example}[Deletion can increase cost without bound]\label{ex:fan}
Take the edges of an $n$-gon, $n\ge4$, together with the diagonals
in a triangulation from one vertex. An edge $ij$ asserts equality
of two scalar coordinates $x_i=x_j$ over any field. An edge is
forced exactly when its endpoints are connected by supplied edges.
On the triangulated graph the binary rules on triangles are complete.
Indeed, a path together with its missing edge gives a cycle. A chord
splits the cycle into two shorter cycles, so induction first derives
the chord and then the missing edge. Every cycle of length greater
than three has such a chord. At most two rules have any given head.

Delete the diagonals. On the boundary alone the minimum number of
auxiliaries at width $k$, even with $R=2$, is
\[
                    \left\lceil\frac{n-2}{k-1}\right\rceil-1 .
\]
To see the lower bound, give all but one boundary edge. Trace the
first derivation of the missing edge backwards, using the first
production of each derived label. All $n-1$ inputs are necessary.
With $v$ derived labels the connected proof graph has at least
$n-2+v$ edges and at most $kv$. Only the final derived label is
visible. For equality group the $n-2$ consecutive triangles into
blocks of at most $k-1$ triangles. Keep their separating diagonals
as hidden equalities. On each block any side follows from all the
others, using width at most $k$. Starting at the ends of the chain,
derive the separators towards the block of the missing edge.
Thus the bound holds even for linear auxiliaries. The retained boundary is not a closed set in the original
system, since it forces all the deleted diagonals.
\end{example}

\section{Independent factors}\label{sec:independent}

For a family $(c_\alpha)$ on the same finite label set $E$, join
$x$ to $y$ by an undirected edge if for some $\alpha$ there is an
inclusion-minimal set $S\subseteq E\setminus\{y\}$ with
$y\in c_\alpha(S)$ and $x\in S$. Keep isolated labels. This is
the definite Horn form of splitting a language by its prime
implicates~\cite{Wu,Van}. We include the argument to clarify the
common partition used below.

\begin{proposition}[Common factors]\label{prop:split}
The components of this graph form the unique finest partition
such that, for every $\alpha$ and $S\subseteq E$,
\begin{equation}\label{eq:split}
          c_\alpha(S)=\bigcup_i (c_\alpha|E_i)(S\cap E_i).
\end{equation}
Exactly the coarsenings of this partition have the same property.
\end{proposition}
\begin{proof}
For $y\in c_\alpha(S)\setminus S$ take a minimal subpremise.
Every member lies in the component of $y$, also allowing the
subpremise to be empty. This proves one inclusion, and monotonicity
the other. In any partition satisfying~\eqref{eq:split}, the part
of a minimal premise in the block of its head already suffices.
Minimality keeps the whole premise there.
\end{proof}

Suppose a record $r(\alpha)$ is available for each index. Say it
determines $c_\alpha$ if equal records imply equal closures.
By~\eqref{eq:split} this is equivalent to determining every
factor. Also, for a nonempty subfamily the pointwise intersection
of its closures equals that of the whole family if and only if
this holds on every factor. Indeed, intersecting the right sides
of~\eqref{eq:split} can be done separately on the disjoint blocks.

\paragraph{Application to indexed families.}
For example, let the index be $g\in G=\operatorname{Gal}(K/F)$
for a finite Galois extension, and assume $c_g$ is constant on
conjugacy classes. The right periods
$N=\{a:c_{ga}=c_g\text{ for all }g\}$ form a normal subgroup.
Indeed they are closed under products and inverses, and applying class invariance
to both sides of $c_{ga}=c_g$ gives normality. For a Galois intermediate field $D/F$, the map $g\mapsto c_g$
factors through restriction to $D$ precisely when $\operatorname{Gal}(K/D)\le N$.
The Galois correspondence makes $K^N$ the least such field.
By~\eqref{eq:split}, $N$ is the intersection of the period groups
of the factors. Thus the least field is the compositum of their
least fields.

\begin{theorem}[Exact product budgets]\label{thm:product}
Let $E=\bigsqcup_{i=1}^m E_i$, $m\ge1$, satisfy~\eqref{eq:split}
for a closure $c$. Put $c_i=c|E_i$, $L=c(\varnothing)$ and
$L_i=L\cap E_i$. In the conservative model,
\begin{equation}\label{eq:product}
          \boxed{\displaystyle
          \Reg(c)=\tau(L)+\sum_i\Reg(c_i/L_i).}
\end{equation}
In particular, if $L=\varnothing$ the whole feasible region is
the sum of the factor regions. The formula holds with any of the
specified per-head bounds.
\end{theorem}
\begin{proof}
By Proposition~\ref{prop:constants} we can remove $L$. On the
remaining ground set each union of complete blocks is closed,
since every remaining factor closes the empty input to itself.
Omit empty blocks and apply Theorem~\ref{thm:flag} to the
successive unions. Each layer is the corresponding factor by
independence. Conversely, combine local proofs with disjoint
auxiliary names. Their computations are independent, and their
costs add as upper bounds. On the empty ground set the empty proof
suffices, and an empty block contributes $\up(0,0,0)$.
\end{proof}

The correction in~\eqref{eq:product} is necessary. For two
unconditional singleton factors the joint minimum is $(0,1,2)$.
Summing the uncorrected minima gives $(0,2,2)$, counting the
same empty body twice.

\begin{corollary}[Polynomial predicates mixing factors]\label{cor:poly}
Let the visible predicates be zeros of linear forms on a finite-dimensional
space $V$ over any field $K$. Allow a single auxiliary
to be the common zero set of any finite list of polynomials of
degree at most $D\ge1$. For any product partition of the visible
closure the same formula~\eqref{eq:product} holds for these semantic
regions, using the given representations of the factors.
\end{corollary}
\begin{proof}
Remove zero forms as above. Let $U_i\subseteq V^*$ be the span of
the forms in block $i$. Their sum is direct. Otherwise the union
of bases chosen from the lists would contain a minimally dependent
set meeting two blocks. Any member is then a consequence of the
others with a minimal premise crossing blocks.

Choose coordinates identifying $V$ with the product of the $U_i^*$
and an unused space. In the flag proof each earlier block is set
to zero, leaving the current block free. Set all further coordinates
to zero in the extracted proof. Every local input still has exactly
the same visible consequences and substitution preserves degree and
soundness. Conversely, pull back each local proof along its coordinate
projection and take the union. The same two substitutions show that
unused ambient coordinates do not change a factor's region.
\end{proof}

In particular, for $m$ independent copies of a list without zero
forms, every nonnegative linear objective has minimum $m$ times
its one-copy minimum. The global search may use polynomials involving
coordinates of all $m$ copies at once.

\section{Gluing along shared tests}\label{sec:glue}

We now use semantic presentations. Let $m\ge2$. The object sets
$X_i$ have surjections $q_i:X_i\to Y$. Global objects are tuples
$(x_1,\ldots,x_m)$ with a common value $q_i(x_i)=y$. Denote the
space of these tuples by $X$, its coordinate projections by $\pi_i$
and the common map by $q$. The visible label sets $E_i$ have
pairwise intersection $J$, with $E=\bigcup_i E_i$. The shared
labels $J$ are predicates on $Y$. Every private label is read
on its own coordinate. Write $P_i,P$ for these systems, with
closures $c_i,c$. For $D\subseteq J$, $Y(D)$ denotes the common
truth set of the labels in $D$ on $Y$.

Assume that each $E_i$ is globally closed. For each $i$ and
$S\subseteq E_i$ assume
\begin{equation}\label{eq:projection}
                   q_i(X_i(S))=Y(J\cap c_i(S)).
\end{equation}
Thus all constraints that an input places on the common value are
expressed by its shared consequences. We require that local
admissible predicates pull back along $\pi_i$ and that, for each
$i$, some section $\sigma_i:X_i\to X$ of $\pi_i$ pulls global
admissible predicates back to admissible local ones. These are
the language assumptions for this section.

\begin{lemma}[One exchange]\label{lem:exchange}
For $S\subseteq E$ put $S_i=S\cap E_i$ and
$J_*=\bigcup_i(J\cap c_i(S_i))$. Then
\[
      \pi_i(X(S))=X_i(S_i\cup J_*),\qquad
      c(S)=\bigcup_i c_i(S_i\cup J_*).
\]
Consequently the union of sound complete local presentations,
with disjoint auxiliary labels, is sound and complete globally.
\end{lemma}
\begin{proof}
Every global solution satisfies $J_*$. Conversely, a point in
$X_i(S_i\cup J_*)$ has a common value satisfying each side's
shared consequences. By~\eqref{eq:projection} choose points with
that value independently on all remaining sides. This proves
the projection formula and hence the formula for $c$. Forward
chaining first derives $J_*$ and can then run every local proof
with the extra inputs. Soundness holds on each projected tuple.
The union may have more rules with a shared head than any one
local presentation.
\end{proof}

Closed sides alone do not suffice for this lemma. Take $Y$ to
be all Boolean assignments satisfying $a,b\to d$, let both $q_i$
be identities, and take $E_1=\{a\}$, $E_2=\{b,d\}$ with $J$
empty. Both sides are closed and both local closures are the
identity. Their union misses the global consequence $d$ of
$\{a,b\}$. Here~\eqref{eq:projection} already fails for $\{a\}$.

\subsection{How much can a shared auxiliary save?}

Put $L_i=X(E_i)$. For an admissible truth set $H\subseteq X$
let $d(H)=|\{i:L_i\subseteq H\}|$. Let $\mathcal C$ consist of
the admissible truth sets with $d(H)\ge2$, excluding $X$ and the
truth sets of labels in $J$.

\begin{theorem}[Bound on sharing]\label{thm:saving}
With no per-head bound, assume the local minima $A_i=A(P_i)$
are finite. Then $A=A(P)$ satisfies
\begin{equation}\label{eq:saving}
             0\le\sum_i A_i-A\le
                  \sum_{H\in\mathcal C}(d(H)-1).
\end{equation}
If $\mathcal C$ is infinite, the right side may be restricted to
the distinct members used in an optimal presentation.
\end{theorem}
\begin{proof}
The left inequality follows from Lemma~\ref{lem:exchange}.
Normalize an optimal global presentation $\Pi$ as follows. First
delete identically true auxiliaries from bodies and discard rules
producing them. Merge auxiliary names with the same truth set.
Replace an auxiliary copy of a shared visible predicate by one
fixed visible name for that predicate. These substitutions map
each old body to a single new body. They preserve soundness
and each old derivation, with repeated steps omitted. Thus the
visible closure is unchanged and no cost increases. A per-head
count could increase, which is why we assume $R=\infty$.

For each $i$, take $T_i=\Sat_\Pi(E_i)$ in the normalized presentation.
Keep its auxiliary names and the rules with bodies inside $T_i$.
Every head also lies there and the visible part is exactly $E_i$.
Pull the predicates back along $\sigma_i$. The resulting rules
are sound. For $S\subseteq E_i$ we have $X(S)=\pi_i^{-1}(X_i(S))$,
so surjectivity gives $c(S)\cap E_i=c_i(S)$. Derivations from $S$
stay inside $T_i$, proving local completeness.
If an auxiliary with truth set $H$ belongs to $r_H$ of the sets
$T_i$, soundness gives $r_H\le d(H)$. For $r_H\ge2$ normalization
ensures $H\in\mathcal C$. The extracted proofs consequently satisfy
\[
       \sum_i A_i\le\sum_H r_H
       \le A+\sum_{H:\,r_H\ge2}(d(H)-1),
\]
where $H$ runs over the auxiliary predicates of $\Pi$.
\end{proof}

\subsection{An exact description using local proofs}

Say that a predicate \emph{descends to the interface} if it is of
the form $q^{-1}(B)$ for some $B\subseteq Y$. We impose the following
extra hypothesis only where specified:
\begin{equation}\label{eq:descent}
 \text{Every admissible $H$ with $d(H)\ge2$ descends to the interface.}
\end{equation}
Since $q$ is onto, $B$ is unique. Its local pullbacks are
admissible by the section assumption. By~\eqref{eq:projection},
$q(L_i)=q_i(X_i(E_i))=Y(J)$ for every $i$. Thus under descent
every $H\in\mathcal C$ has $d(H)=m$.

\begin{theorem}[Local description of the whole region]\label{thm:normal}
Assume~\eqref{eq:descent}. Take complete sound local presentations,
using private auxiliary names initially. Partition the auxiliary names into
classes with at most one name per side in each class. A nonsingleton
class is allowed only if the predicates are pullbacks of the same
set $B\subseteq Y$. Identify the names within each class.
Use the union of the resulting rule sets, counting identical bodies
and identical rules only once. Keep only unions satisfying the
prescribed bound $R$ on every head.

The upward closure of the cost vectors obtained in this way is
exactly $\Reg(P)$. This holds for finite $R$ as well as $R=\infty$.
\end{theorem}
\begin{proof}
Each identification preserves truth on $X$. It preserves all local
derivations, so Lemma~\ref{lem:exchange} proves completeness.
For the converse take any global presentation without merging
anything. Extract the $m$ presentations using $T_i$ as above. If
an original auxiliary occurs on several sides, soundness gives
$d(H)\ge2$. Its restrictions via the sections are all pullbacks
of the same $B$ by~\eqref{eq:descent}. Identify precisely the
copies of that original name. As a syntactic rule set the union
is a subset of the original one, so each cost and each per-head
count is bounded by the original value.
\end{proof}

For finite $\mathcal B\subseteq\mathcal C$ let $a_i(\mathcal B)$ be
minimum number of other auxiliaries needed on side $i$ when
one name is available for each $H=q^{-1}(B)\in\mathcal B$,
denoting $q_i^{-1}(B)$. These names are free only in the local
count. A side may ignore them but must derive any it uses.
\begin{corollary}\label{cor:menu}
Under~\eqref{eq:descent}, with finite local costs and $R=\infty$,
\[
         A=\min_{\mathcal B\subseteq\mathcal C,\ |\mathcal B|<\infty}
             \Bigl(|\mathcal B|+\sum_i a_i(\mathcal B)\Bigr).
\]
If $\mathcal C$ is finite, the saving equals $(m-1)|\mathcal C|$
exactly when on each side some minimum presentation uses all
predicates of $\mathcal C$ as auxiliary labels.
\end{corollary}
\begin{proof}
For the upper bound pay once for each chosen name and identify
its local occurrences. Conversely normalize an optimal global
proof as in Theorem~\ref{thm:saving}. Choose $\mathcal B$ to contain
exactly the predicates appearing in two or more extracted proofs.
Every other name occurs on at most one side. This gives
$|\mathcal B|+\sum_i a_i(\mathcal B)\le A$.

For a minimizing choice, $A_i\le|\mathcal B|+a_i(\mathcal B)$.
Thus $\sum_i A_i-A\le(m-1)|\mathcal B|$. Attaining $(m-1)|\mathcal C|$
requires $\mathcal B=\mathcal C$ and equality on every side.
Conversely, minimum local proofs using all these names can share
them, attaining the bound of Theorem~\ref{thm:saving}.
\end{proof}

\section{Conjunctions can attain the full saving}\label{sec:conjunction}

Allow \emph{all} conjunctions of visible predicates as auxiliaries,
including the empty conjunction. The construction below reuses
conjunctions in the same way that ensemble computation reuses
disjunctions of subsets of inputs~\cite{JKKK}. The lower bound
also covers feedback and auxiliaries involving private labels.

\begin{theorem}\label{thm:conjunction}
For every $p\ge2$ and $m\ge2$ there is a system with $p$ shared
labels on $m$ sides whose common graph of Proposition~\ref{prop:split}
is connected. At width two and without a per-head cap,
\[
       |\mathcal C|=2^p-p-1,\qquad
       A_1=\cdots=A_m=A=2^p-p-1 .
\]
The saving is $(m-1)(2^p-p-1)$, with $2(2^p-p-1)$ private labels per side.
\end{theorem}
\begin{proof}
Let $J$ consist of $p$ independent Boolean inputs and
$Y=2^J$. For each $T\subseteq J$ with $|T|\ge2$ introduce on
side $i$ a private pair of labels $b_{i,T},d_{i,T}$. The objects
of that side are all truth assignments satisfying
\begin{equation}\label{eq:conj}
                 T\cup\{b_{i,T}\}\longrightarrow d_{i,T}
                 \qquad(|T|\ge2).
\end{equation}
Projection forgets the private labels. All private labels can
simultaneously be set to true, so~\eqref{eq:projection} holds
and sections setting the other private labels to true preserve
conjunctions. They can also all be false on any other side, so
each $E_i$ is closed. The displayed premises are minimal. The
case $T=J$ connects all shared inputs, and every private label
is connected to them.

If a conjunction holds on $L_i$, all its conjuncts belong to $E_i$
by closedness. If it holds on two such loci its conjuncts must
belong to $J$. All shared conjunctions are distinct on $Y$ and
are true on every $L_i$. Removing the empty and singleton ones
gives exactly $\mathcal C$. In particular~\eqref{eq:descent} holds.

Use one auxiliary $h_T$ for each such $T$. Derive it from the
two inputs for $|T|=2$, and otherwise from $h_{T\setminus\{x\}}$
and any fixed $x\in T$. The rule $h_T,b_{i,T}\to d_{i,T}$
then gives~\eqref{eq:conj} on every side. These rules are complete
because no premise of~\eqref{eq:conj} uses a private output.

For the lower bound work on one side and omit its index. Choose
one fixed defining conjunction per auxiliary name. For each $T$ run
the proof on
$S_T=T\cup\{b_T\}$ up to the first production of $d_T$.
The assignment with exactly $S_T\cup\{d_T\}$ true is a model.
Hence no other new visible label can occur, and every auxiliary used
is a conjunction of a subset of $S_T\cup\{d_T\}$ by soundness.
If any used auxiliary mentions $b_T$ or $d_T$, charge one such
name to $T$. It cannot occur on the corresponding run for any
other subset, which forces neither private label.

Otherwise the last rule must have $b_T$ itself as a premise.
Indeed, with all private labels false every conjunction of shared
inputs can hold while $d_T$ fails. The other premise must then
require every member of $T$, since omitting even one permits
$b_T$ true and $d_T$ false. As $|T|\ge2$, that premise is an
auxiliary with defining set exactly $T$. Charge it to $T$.
These shared-only charges are distinct, and none coincides with
a private charge. Hence every side requires $|\mathcal C|$ names.
Theorem~\ref{thm:saving} gives the same lower bound globally.
\end{proof}

The exponent counts \emph{shared} labels. Taking $p=m=2$ recovers
the opening example.

\section{Linear tests on a common subspace}\label{sec:linear}

Let $m\ge2$. Over a field $K$ take $U_i=W\oplus V_i$ for $1\le i\le m$, with
$U=W\oplus\bigoplus_i V_i$. A visible list $E_i$ of nonzero
vectors spans $U_i$. A vector $v$ denotes the equation $x(v)=0$
on a functional $x\in U_i^*$. The same equation on $U^*$ gives
its global interpretation. Each list contains exactly one common
representative of every one-dimensional subspace of $W$, and has
no other vectors in $W$. These representatives form $J$. The
lists are finite, so if $\dim W\ge2$ the field must be finite.

This is the represented setting of generalized parallel connection
along a projective geometry~\cite[Section~11.4]{Oxley}. The objects
in $U^*$ are precisely tuples of local functionals agreeing on
$W$. For $S\subseteq E_i$ write $M(S)=\spn_K S$. The possible
restrictions of a local functional annihilating $S$ are
\begin{equation}\label{eq:projlin}
       \{y\in W^*:y(M(S)\cap W)=0\}.
\end{equation}
Indeed, extend $y$ by zero on $M(S)$, then to $U_i$.
This gives~\eqref{eq:projection} since every direction in $W$
is visible. Also $E_i$ is closed, since the other private vectors
are outside $U_i$. The projections admit linear sections.

With auxiliary predicates given by simultaneous equations of degree
at most an integer $D\ge1$, write $A_i,A$ for the local and global minima with
$R=\infty$. They are finite. One can realize each valid implication
by a binary chain of partial conjunctions, using systems of linear
equations. In the two-side case, if $A_{i/W}$ denotes the minimum
on the private labels of side $i$ after annihilating $W$, then
\begin{equation}\label{eq:linearflag}
     \max\{A_1+A_{2/W}, A_2+A_{1/W}\}\le A\le A_1+A_2 .
\end{equation}
The upper bound follows from Lemma~\ref{lem:exchange}. For the
lower bounds cut at either $E_i$ in Theorem~\ref{thm:flag},
omitting empty layers. Restriction has the same cost as the original side by projection and a linear section. Contraction leaves the other side with $W$
annihilated.

\subsection{The cost of the shared directions}

Call $S\subseteq E_i$ \emph{thin} if $\dim(M(S)\cap W)\le1$.
This measures the dimension of the shared information implied by
the input. Counting the shared labels in the input itself would
miss directions obtained from private labels.

\begin{lemma}[Completion from thin inputs]\label{lem:thin}
Suppose a sound local presentation gives all visible consequences
on every thin input. Adding any sound system of rules on $J$ that
generates the span closure on $J$ makes it complete on all inputs.
\end{lemma}
\begin{proof}
Given $F\subseteq E_i$, choose $B\subseteq F$ whose images form
a basis of the image of $M(F)$ in $U_i/W$. Thus $M(B)\cap W=0$.
For each $x\in F$ write $x=b_x+w_x$ with $b_x\in M(B)$ and
$w_x\in W$. The input $B\cup\{x\}$ is thin. Whenever $w_x\ne0$
the proof from that input gives the visible direction of $w_x$.

Since $M(F)=M(B)\oplus\spn\{w_x:x\in F\}$, these directions
span $M(F)\cap W$. The rules on $J$ yield every direction of
this intersection. For any target $y\in E_i\cap M(F)$ write
$y=b+w$ in the same way. If $w=0$, the proof from $B$ suffices.
Otherwise use $B$ and the visible direction of $w$. This input
is again thin. All these deductions can be replayed from $F$ by
monotonicity.
\end{proof}

Put
\[
        N=\binom{|J|}{2},\qquad v_J=(0,N,N).
\]
In what follows, adding a vector to a region translates the region.

\begin{theorem}[Exact correction for a common subspace]\label{thm:linear}
In the represented system above, suppose each auxiliary denotes the
solution set of a finite system of affine linear equations. For
every integer $k\ge2$ and $R=\infty$,
\begin{equation}\label{eq:shift}
 \boxed{\displaystyle
       \Reg(P)+(m-1)v_J=\sum_{i=1}^m\Reg(P_i).}
\end{equation}
In particular, in every interface dimension,
\begin{equation}\label{eq:lin}
                          A(P)=\sum_i A(P_i).
\end{equation}
For $\dim W\le1$ the correction vanishes. In higher dimensions
the minimum body count and the minimum rule count each fall
short of the corresponding sum of local minima by $(m-1)N$.
Example~\ref{ex:paircost} exhibits a nonzero correction.
\end{theorem}

\begin{proof}
We first compute the cost of the rules internal to $J$. We then
separate these rules from the rest of a presentation.

\smallskip\noindent
\emph{One rule per pair suffices.}
On each projective line use the rank-two uniform matroid
construction of~\cite[Theorem~25 in the preprint]{BBM}.
Explicitly, put its points in cyclic order. A consecutive pair
produces the point immediately after the pair. For a nonconsecutive
pair choose one endpoint and produce its successor. This supplies
a consecutive pair, which in turn generates the entire line.
Each pair lies on a unique line, so this uses exactly $N$ bodies
and $N$ rules. Closing under lines gives the whole span on $J$,
by forming linear combinations two vectors at a time. A zero partial
sum needs no label. If $|J|\le1$ use the empty system. Denote the
resulting rules by $\Delta$.

\smallskip\noindent
\emph{Every pair is necessary after normalization.}
In a global or a local presentation remove tautological auxiliaries
and replace auxiliary copies of shared tests by the corresponding
visible labels, as in Theorem~\ref{thm:saving}. Also delete rules
whose head is in the body. None of the three costs increases.
The empty input now produces nothing. For $j\in J$ the singleton
$\{j\}$ produces no further label. Indeed, an affine subspace
containing the hyperplane $j^\perp$ is either that hyperplane
or the whole space. All auxiliary labels of these types have been
removed, and $j$ is the unique visible label for its direction.

Any distinct $j,j'\in J$ imply a third visible point on their
line. The first new label derived from $\{j,j'\}$ must therefore
use exactly this pair as its body. Hence discarding the rules with
body contained in $J$ saves at least $v_J$ in a normalized complete
presentation. These deletions preserve all deductions on thin local
inputs, since at most one shared direction can then appear and no
nontrivial rule has a singleton or empty body in $J$.

\smallskip\noindent
\emph{From local proofs to a global proof.}
Start with local presentations of budgets $u_i$. Normalize them,
choose disjoint auxiliary names and discard the rules with body
contained in $J$. By Lemma~\ref{lem:thin}, one copy of $\Delta$
completes all the resulting presentations. Lemma~\ref{lem:exchange}
then gives a global presentation within
\[
               \sum_i (u_i-v_J)+v_J=\sum_i u_i-(m-1)v_J.
\]
Each $u_i\ge v_J$, so this is a nonnegative budget. This proves
the inclusion from right to left in~\eqref{eq:shift}.

\smallskip\noindent
\emph{From a global proof to local proofs.}
Take a normalized global presentation within budget $u$. Extract
the local presentations on $T_i=\Sat_\Pi(E_i)$ as in
Theorem~\ref{thm:saving}, using linear sections. Consider an
\emph{auxiliary} label in two distinct sets $T_i,T_j$. Its truth
set contains $U_i^\perp$ and $U_j^\perp$ by soundness. It contains
zero, so it is a linear subspace and contains
\[
       U_i^\perp+U_j^\perp=(U_i\cap U_j)^\perp=W^\perp .
\]
It is therefore $H^\perp$ for a subspace $H\le W$. Normalization
gives $\dim H\ge2$. Pullback to either side keeps exactly the
condition of annihilating $H$, since a section preserves the
restriction to $W$. If the label were derived on a thin input
$S$, soundness would imply $H\subseteq M(S)\cap W$, a contradiction.

Delete every such auxiliary and all rules mentioning it. Delete
also every rule with body contained in $J$. The surviving local
proofs still work on thin inputs. Their auxiliary sets are disjoint.
A body occurring in two of them could contain only labels of $J$,
so their bodies and rules are disjoint as well. The mandatory pair
bodies were discarded once from the global proof. The surviving
costs therefore sum to at most $u-v_J$. Adding $\Delta$ on each
side completes the proofs at total cost at most
$u-v_J+mv_J=u+(m-1)v_J$. Upward closure proves the remaining
inclusion. Taking the first coordinate gives~\eqref{eq:lin}.
\end{proof}

\begin{example}[Positive cost on every side]\label{ex:positive}
Let $W$ be a plane over $\F_2$ with all three directions visible.
Fix $w\in J$ and give each side two independent private coordinates
$x_i,y_i$ and the three private forms $x_i,y_i,w+x_i+y_i$.
At width two the three private labels imply $w$, yet no pair
among them gives a new visible label. Thus $A_i\ge1$.
One auxiliary for $x_i+y_i$ suffices. Use the binary rules on
the two triangles $\{x_i,y_i,x_i+y_i\}$ and
$\{x_i+y_i,w,w+x_i+y_i\}$ and the rules on $J$.
Completeness follows by applying Lemma~\ref{lem:exchange} first
to the triangles and then along $w$ to the plane, treating the
auxiliary as a test in the enlarged system. Hence $A=m$ by
Theorem~\ref{thm:linear}, even though all the labels belong to
one component of Proposition~\ref{prop:split}.
\end{example}

For $D>1$ the linear-subspace argument can fail. In the coordinates
$z,x_1,x_2$ of the introduction the set $x_1x_2=0$ contains both
full-side loci, but its membership is not determined by $z$. This
shows a failure of descent alone. It does not establish a strict
saving for polynomial auxiliaries.

\section{Bounding the number of rules per head}\label{sec:fan}

The union in Lemma~\ref{lem:exchange} need not respect a finite
cap $R$. Write
\[
 t_R(d)=\max\left\{0,\left\lceil\frac{d-R}{R-1}\right\rceil\right\}
       \quad(R<\infty),\qquad t_\infty(d)=0 .
\]
Suppose that auxiliary copies of shared predicates are admissible.
If local proofs respect the cap and their union has $d$ rules for
a shared head $j$, the excess can be repaired at additional cost
at most $(t_R(d),t_R(d),t_R(d))$. While more than $R$ rules have
head $j$, redirect $R$ of them to a fresh copy $h$ of $j$ and add
$h\to j$. This reduces the current count by $R-1$. It preserves
each deduction, uses at most one new body and adds one rule.
Do this independently for every overloaded shared head.

\Needspace{11\baselineskip}
\begin{theorem}[Triangles sharing a point]\label{thm:fan}
Over any field take independent coordinates $z,x_1,\ldots,x_m$
with $m\ge2$. The labels are the zero tests of the forms
\[
                  z,\qquad a_i=x_i,\qquad b_i=z+x_i
                         \quad (1\le i\le m).
\]
For every $k\ge2$ and $R\ge2$ including infinity, put $t=t_R(m)$.
In the conservative model, and in any semantic model allowing
copies of the predicate $z=0$,
\begin{equation}\label{eq:fan}
            \boxed{\Reg_{k,R}(P)=\up(t,\,3m+t,\,3m+t).}
\end{equation}
\end{theorem}
\begin{proof}
On each triple the three binary rules deriving a member from the
other two are complete. By Lemma~\ref{lem:exchange} their union
is complete. Only $z$ has more than one rule. The construction
above proves the upper bound.

For the lower bound take any conservative presentation. Erase
the saturation of the empty input, removing its members from
bodies and dropping rules with heads in it, as in the proof of
Theorem~\ref{thm:flag}. This removes only auxiliary labels, leaves
no empty body and does not increase any cost. In the resulting
presentation let
\[
 T_i=\Sat_\Pi(\{z,a_i,b_i\}),\qquad Z=\Sat_\Pi(\{z\}).
\]
The visible part of $T_i$ is exactly the displayed triple, and
$Z$ has only $z$ visible. Call a body \emph{private to $i$} if
it is contained in $T_i$ and in no other $T_j$.

\smallskip\noindent
\emph{At least three private bodies per triple.}
From $\{z,a_i\}$ one must derive $b_i$. The first step leaving
$Z\cup\{a_i\}$ uses a body $B_a$ containing $a_i$ with all its
other members in $Z$, since $Z$ is rule-closed. Similarly obtain
$B_b$ from $\{z,b_i\}$. They are distinct and private to $i$.

Suppose they are the only two private bodies. Any body in $T_i$
producing $b_i$ is private, since every $T_j$ is rule-closed and
$b_i$ belongs only to $T_i$. The first production of $b_i$ from
$\{z,a_i\}$ cannot use $B_b$ because $b_i\in B_b$. Thus
$B_a\to b_i$ is a rule, and similarly $B_b\to a_i$.
Now start from $\{a_i,b_i\}$. To derive $z$ there must be a first
new label. Its nonempty body is private and is contained in
$\{a_i,b_i\}$. Hence either $B_a=\{a_i\}$ or $B_b=\{b_i\}$.
The corresponding rule contradicts conservativity on a singleton.

\smallskip\noindent
\emph{Additional bodies needed to reach the shared head.}
Use as vertices all labels lying in at least two of the sets
$T_i$, together with terminals $1,\ldots,m$. The only visible
vertex among the labels is $z$. For each rule headed by a label
vertex with body contained in some $T_i$, draw a directed edge
from the head. Its target depends only on the body. For a private
body take its terminal $i$. Otherwise choose one fixed member
of the body, necessarily a label vertex. Parallel edges are allowed.

Every terminal is reachable from $z$. In a derivation of $z$ from
$\{a_i,b_i\}$, trace its first production backwards. At each
nonprivate body the selected premise is a label vertex produced
strictly earlier, since neither input is a label vertex. This
process ends at terminal $i$. If $s$ auxiliary vertices are
reachable, the reachable graph has at least $m+s$ edges, since each
vertex other than $z$ needs an incoming edge. Only $z$ and the $s$
reachable auxiliary vertices can have outgoing edges. For finite $R$ this gives
\[
                         R(s+1)\ge m+s,\qquad s\ge t .
\]
For $R=\infty$ the second inequality is automatic. Reaching the
$s$ auxiliary vertices requires at least $s$ distinct nonprivate
bodies, since each body has a single target. Together with the
$3m$ private bodies this gives at least $3m+t$ bodies and hence
at least as many rules.
\end{proof}

For $m=5$ the simultaneous minima illustrate the effect of the cap.
\begin{center}
\begin{tabular}{@{}rccc@{}}
\toprule
Rules per head & Auxiliary labels & Distinct bodies & Rules\\
\midrule
$2$ & 3 & 18 & 18\\
$3$ & 1 & 16 & 16\\
$\infty$ & 0 & 15 & 15\\
\bottomrule
\end{tabular}
\end{center}

For a fixed alphabet of a simple binary matroid, the minimization
of circuit clauses is treated in~\cite[Theorem~17 in the preprint]{BBM}.
In the present problem extra names are allowed. They become
necessary as soon as the number of triangles exceeds the cap.

\begin{example}[Why the correction is necessary]\label{ex:paircost}
Take independent coordinates $z,u,x_1,\ldots,x_m$ over $\F_2$
and let $W=\spn\{z,u\}$. Use all
three shared labels $z,u,z+u$, and take private labels $x_i,z+x_i$
on side $i$. Each side consists of two triangles through $z$.
Their union consists of $m+1$ such triangles. For $R=\infty$,
Theorem~\ref{thm:fan} gives the local minimum $(0,6,6)$ on each
side and the joint minimum $(0,3m+3,3m+3)$. The difference from
the sum of the local minima is $(m-1)(0,3,3)$, exactly as
in~\eqref{eq:shift}. For $R=2$ each side still needs no auxiliary
label, but the union needs $m-1$.
\end{example}

\paragraph{What determines the cost of overlap?}
For independent factors every proof splits along closed cuts.
For overlapping factors, the answer depends on what a common
predicate can express and how it can be derived. In
Theorem~\ref{thm:conjunction} each shared conjunction replaces a
separate name on every side. In Theorem~\ref{thm:linear}, each side retains
its own auxiliary cost, while all sides use one common set of
rules for the shared directions.
Theorem~\ref{thm:fan} isolates a different source of cost. Even a
single shared direction may need several names when many separate
inputs must lead to it through a bounded number of rules.

\Needspace{13\baselineskip}

\section*{Funding}
This work was supported by the National Natural Science Foundation of
China (grant number 12571003).

\section*{AI use declaration}
During the preparation and revision of this manuscript,
generative AI tools were used to assist with literature searches,
comparisons with related work, the development and refinement
of mathematical proof strategies and arguments, construction
of examples, and revision of the exposition.
The author has independently reviewed and verified the
mathematical statements, proofs, and references, and assumes
full responsibility for the content of the manuscript.


\clearpage
\begin{thebibliography}{99}
\bibitem{ANR}
K. Adaricheva, J. B. Nation and R. Rand,
\href{https://doi.org/10.1016/j.dam.2012.08.031}{Ordered direct implicational basis of a finite closure system},
\emph{Discrete Appl. Math.} \textbf{161} (2013), 707--723.

\bibitem{AM}
M. Aguiar and S. Mahajan,
\href{https://pi.math.cornell.edu/~maguiar/a.pdf}{\emph{Monoidal Functors, Species and Hopf Algebras}},
CRM Monograph Series \textbf{29}, American Mathematical Society, 2010.

\bibitem{Cycl}
A. Amarilli, P. Bourhis, M. Monet and P. Senellart,
\href{https://doi.org/10.1007/s00224-018-9901-2}{Evaluating Datalog via tree automata and cycluits},
\emph{Theory Comput. Syst.} \textbf{63} (2019), 1620--1678.

\bibitem{Key}
K. B\'erczi, E. Boros, O. \v Cepek, P. Ku\v cera and K. Makino,
\href{https://doi.org/10.1137/19M1275681}{Approximating minimum representations of key Horn functions},
\emph{SIAM J. Comput.} \textbf{51} (2022), 116--138.

\bibitem{BBM}
K. B\'erczi, E. Boros and K. Makino,
\href{https://doi.org/10.1016/j.jcta.2023.105838}{Matroid Horn functions},
\emph{J. Combin. Theory Ser. A} \textbf{203} (2024), 105838.
\href{https://arxiv.org/abs/2301.06642}{arXiv:2301.06642}.

\bibitem{BDMT}
A. Bhattacharya, B. DasGupta, D. Mubayi and G. Tur\'an,
\href{https://doi.org/10.1007/978-3-642-14165-2_38}{On approximate Horn formula minimization},
in \emph{ICALP 2010}, Part I, Lecture Notes in Computer Science
\textbf{6198}, Springer, 2010, 438--450.

\bibitem{BCK}
E. Boros, O. \v Cepek and P. Ku\v cera,
\href{https://doi.org/10.1016/j.tcs.2013.09.016}{A decomposition method for CNF minimality proofs},
\emph{Theoret. Comput. Sci.} \textbf{510} (2013), 111--126.

\bibitem{BG}
E. Boros and A. Gruber,
\href{https://arxiv.org/abs/1204.3529}{Hardness results for approximate pure Horn CNF formulae minimization},
arXiv:1204.3529 (2012).

\bibitem{Falk}
M. Falk,
\href{https://doi.org/10.1006/aama.2001.0780}{Line-closed matroids, quadratic algebras, and formal arrangements},
\emph{Adv. Appl. Math.} \textbf{28} (2002), 250--271.
\href{https://arxiv.org/abs/math/0010167}{arXiv:math/0010167}.

\bibitem{FKL}
A. Fl\"ogel, H. Kleine B\"uning and T. Lettmann,
\href{https://www.numdam.org/item/ITA_1993__27_4_327_0/}{On the restricted equivalence for subclasses of propositional logic},
\emph{RAIRO Inform. Th\'eor. Appl.} \textbf{27} (1993), 327--340.

\bibitem{GF}
G. Galbiati and M. J. Fischer,
\href{https://doi.org/10.1016/0304-3975(81)90074-8}{On the complexity of 2-output Boolean networks},
\emph{Theoret. Comput. Sci.} \textbf{16} (1981), 177--185.

\bibitem{Halsey}
M. D. Halsey,
\href{https://doi.org/10.1016/0012-365X(87)90056-2}{Line-closed combinatorial geometries},
\emph{Discrete Math.} \textbf{65} (1987), 245--248.

\bibitem{JKKK}
M. J\"arvisalo, P. Kaski, M. Koivisto and J. H. Korhonen,
\href{https://doi.org/10.1007/978-3-642-31612-8_28}{Finding efficient circuits for ensemble computation},
in \emph{SAT 2012}, Lecture Notes in Computer Science \textbf{7317},
Springer, 2012, 369--382.

\bibitem{Lib}
P. Liberatore,
\href{https://doi.org/10.1007/s10472-024-09955-5}{Common equivalence and size of forgetting from Horn formulae},
\emph{Ann. Math. Artif. Intell.} \textbf{92} (2024), 1545--1584.

\bibitem{Oxley}
J. Oxley,
\emph{Matroid Theory}, 2nd edition,
Oxford University Press, 2011.

\bibitem{Van}
F. Van De Putte,
\href{https://doi.org/10.1093/logcom/exr040}{Prime implicates and relevant belief revision},
\emph{J. Logic Comput.} \textbf{23} (2013), 109--119.

\bibitem{Wu}
M. Wu, D. Zhang and M. Zhang,
\href{https://ojs.aaai.org/index.php/AAAI/article/view/7853}{Language splitting and relevance-based belief change in Horn logic},
in \emph{Proceedings of the Twenty-Fifth AAAI Conference on Artificial Intelligence},
AAAI Press, 2011, 268--273.
\end{thebibliography}
\end{document}